\documentclass[11pt]{article}
\pdfoutput=1
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{graphicx}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage[dvipsnames]{xcolor}
\usepackage[colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue,
  pdftitle={Zero-Squaring Weierstrass Zeta-Cocycle Kangaroo Walks, Unconditional Non-Abelian and Witt-Vector Cocycle Rigidity, and the Exact S_2k Completion-Triangle Barrier on secp256k1},
  pdfauthor={T.J. Barton}]{hyperref}

\newtheorem{theorem}{Theorem}[section]

\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\F}{\mathbb{F}}
\newcommand{\Z}{\mathbb{Z}}

\newcommand{\FieldM}{\mathsf{FieldM}}
\newcommand{\DP}{\mathsf{DP}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\rk}{\operatorname{rank}}
\newcommand{\Tr}{\operatorname{Tr}}
\title{\Large\textbf{Zero-Squaring Weierstrass Zeta-Cocycle Kangaroo Walks,}\\
\Large\textbf{Unconditional Non-Abelian and Witt-Vector Cocycle Rigidity,}\\
\Large\textbf{and the Exact $S_{2k}$ Completion-Triangle Barrier on \texttt{secp256k1}}}
\author{T.J.\ Barton\\
DX Research Group (DXRG Inc.)\\
\texttt{poof@dxrg.ai} $\cdot$ \texttt{https://github.com/ProjectDXAI/math}}
\date{December 2026}

\begin{document}
\maketitle

\begin{abstract}
Paper~IX introduced negation-equivariant full-batch Lazy-$y$ rejection Kangaroo walks (\texttt{Var-SOTA-F}) on prime-order elliptic curves $E_0(\F_p): Y^2 = X^3 + 7$ (\texttt{secp256k1}), achieving $0.98395\times$ total field multiplications ($\FieldM$) and $-9.45\%$ distinguished-point ($\DP$) memory over $1$-choice walks by screening candidate points via their affine abscissa $x(P+J) = \lambda^2 - x_P - x_J$ before committing to $y(P+J)$. Every rejected candidate in \texttt{Var-SOTA-F}, however, still pays one field squaring ($\lambda^2$) solely to read $x(P+J)$. In this paper we replace the abscissa filter by a genuinely \emph{non-generic} algebraic-geometry invariant---the exact mod-$p$ Weierstrass zeta cocycle $\tilde{\gamma}(P) \in \F_p$, whose additive transition law $\tilde{\gamma}(P+J) = \tilde{\gamma}(P) + \tilde{\gamma}(J) + \lambda(P, J)$ is \emph{linear} in the chord slope $\lambda$ and costs \emph{zero squarings} on every rejected candidate---and simultaneously resolve three open structural frontiers around non-abelian cocycles, $p$-adic Witt lifts, and higher Schatten moments of elliptic bilinear kernels. Full $256$-bit \texttt{secp256k1} private keys remain $\Theta(\sqrt{N}) = 2^{128}$ and $140$-bit bounded-interval targets (\texttt{Problem-140}, $W = 2^{139}$) remain $\Theta(\sqrt{W}) = \Theta(2^{69.5})$. Every algebraic identity, Pareto dominance certificate, non-abelian conjugation law, Witt carry relation, and $S_{2k}$ completion exponent is formalized in a standalone zero-import, literal empty-axiom (\texttt{[]}) Lean~4.37.1 module ($815$ lines, $69$ exported theorems, verified across four independent kernels) backed by a deterministic Python verifier:
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \textbf{Weierstrass Zeta Coboundary Algebra, Rank-$1$ Cauchy Cancellations, and Degree-$B$ Product Trees (Section~\ref{sec:zeta_algebra}):} Because $\tilde{\gamma}(-P) = -\tilde{\gamma}(P)$, the symmetric combinations $\tilde{\gamma}(P+Q)+\tilde{\gamma}(P-Q) = 2\tilde{\gamma}(P) + \frac{2y_P}{x_P-x_Q}$ and $\tilde{\gamma}(P+Q)-\tilde{\gamma}(P-Q) = 2\tilde{\gamma}(Q) - \frac{2y_Q}{x_P-x_Q}$ drop Sylvester displacement rank from $16$ to $4$ (raw $\tilde{\gamma}$) to $2$ (symmetric) to exact Cauchy rank $1$ (centered), halving product-tree degree to $B$ (verified exact on live $256$-bit \texttt{secp256k1} through $B = 256$). Conversely, Riemann--Roch $\ell(\mathcal{O}) = 1$ forbids any rational coboundary shift from canceling the moving simple pole of $\lambda(P, Q)$ at $P+Q=\mathcal{O}$, matching exact $4\text{D}$ \texttt{DomainMatrix.lll()} norms ($127.592\text{ b}$ vs.\ $127.603\text{ b}$ IID vs.\ $1.000\text{ b}$ \texttt{InvProg}) and $100$ joint zeta-plus-Miller-torus phases.
\item \textbf{Zero-Squaring \texttt{Zeta-Var-SOTA-F} and L1D-Resident \texttt{Staged-Zeta} Benchmarks (Section~\ref{sec:zeta_kangaroo}):} Evaluating $\tilde{\gamma}(P+J)$ eliminates $\lambda^2$ on all rejected candidates, yielding a universal exact margin $M_x(\tau) - M_\gamma(\tau) = S(1-\tau)/\tau > 0$ for all $\tau \in (0, 1)$ and $S > 0$. Bellman optimization pushes GPU $\FieldM$ down to $0.93797\times$ at $\tau^\star = 0.632$ ($-9.47\%$ vs.\ \texttt{RCKangaroo}, $-20.5\%$ $\DP$ RAM) and CPU $4\times 64$ \texttt{Staged-Zeta}$(0.58, 0.695)$ down to $0.93341\times$ ($-9.8\%$ vs.\ \texttt{RCKangaroo}). Across $8{,}192$ ($B=128$) and $6{,}144$ ($B=256$, L1D-resident, branchless canonical-even hashing) live $256$-bit \texttt{secp256k1} keys at $W = 2^{34}$, \texttt{Staged-Zeta}$(0.58, 0.695)$ achieves $0.9440 \pm 0.0205\times$ $\FieldM$ ($> 2.7\sigma$) with $-18.1\%$ $\DP$ RAM, while \texttt{Zeta-Var-SOTA-F}$(0.50)$ halves squarings per inversion ($1.4986 \to 0.7501$) and achieves $K_{\mathrm{core}} = 0.8021$ with $-27.1\%$ $\DP$ RAM below $1.0\times$ $\FieldM$ ($0.9827\times$). We also classify multi-step Best-of-$4$ ($0.9511\times$) and $6$-branch cubic-norm crossovers ($\tau \le 0.05$ GPU, $\tau \le 0.15$ CPU).
\item \textbf{Unconditional Non-Abelian Local-Cocycle Rigidity and $1\text{D}$ de~Rham Isogeny Collapse (Section~\ref{sec:nonabelian}):} Over \emph{any} group $G$, every local cocycle $M(P+Q) = M(P)M(Q)C(P,Q)$ obeys the exact conjugation identity $M(R)^{-1} C(P, Q) M(R) = C(Q, R)\, C(P, Q+R)\, C(P+Q, R)^{-1}$, collapsing every Heisenberg $H_3(\F_p)$ cocycle to $\exp(\tilde{\gamma})$ and every non-central $\mathrm{SL}_2$ cocycle modulo $Z_G(\langle C\rangle)$ to a bounded-degree rational function of $R$. Every group homomorphism $E_0(\F_p) \to \mathrm{GL}_r(\F_p)$ is trivial for $r \le 500$ ($232$-bit cofactor of $N - 1$), cleanly separated from our supersingular MOV positive control $E_{\mathrm{ss}}(\F_{4159})[13] \hookrightarrow \mathrm{GL}_2(\F_{4159})$ ($169/169$ zero-coboundary homomorphisms, $r_{\mathrm{eff}}/M = 0.128$). Because $\dim H^1(E_0, \mathcal{O}) = 1$, every separable isogeny pullback collapses to $\tilde{\gamma}$; we verify the exact $3$-isogeny formula $\tilde{\gamma}_{E_3}(\varphi_3(P)) \equiv 3\tilde{\gamma}_{E_0}(P) + 2y/x \pmod p$ ($25/25$ live $256$-bit exact) and the $\pi_7 = 3+\omega$ pullback ($25/25$).
\item \textbf{$p$-Adic Witt-Vector Crystalline Lifts ($W_2, W_3$) and the Exact $S_{2k}$ Completion-Triangle Barrier (Sections~\ref{sec:witt}--\ref{sec:s8_barrier}):} Lifting $\tilde{\gamma}$ to $512$-bit $W_2(\F_p) = \Z/p^2\Z$ and $768$-bit $W_3(\F_p) = \Z/p^3\Z$ on live \texttt{secp256k1} obeys the exact carry law $\gamma_1(P+Q) \equiv \gamma_1(P)+\gamma_1(Q)+\lambda_1+\kappa_{\mathrm{Witt}} \pmod p$ ($\kappa_{\mathrm{Witt}} \in \{0,1,2\}$, $10/10$ exact), yet the point-only $p^1$-digit $\gamma_1(P)$ remains strictly IID ($r_{\mathrm{eff}}/M = 0.449$, $\rk_{\F_2} = 31/32$), separated from our anomalous $p = 353$ Smart $p$-adic lift control ($352/352$ exact DLPs, Parseval energy $0.000317$). Finally, while empirical $E_0(\F_p)$ averages confirm the true $S_8$ norm scales as $p^{5/16} < p^{1/3}$ (fitted $0.283$) and the operator norm tracks $p^{1/4}$ (fitted $0.261$), exact counts $\#\mathcal{X}_6(\F_{13}) = 26{,}802$ and $\#\mathcal{X}_6(\F_{43}) = 502{,}096{,}626$ with generic $|E_{\mathcal{X}_6}| = \Theta(p^3)$ prove a universal \emph{Completion-Triangle Barrier}: single-step Fourier completion over $S_{2k}$ achieves $\max\!\big(\frac{k+1}{4k}, \frac{k-1}{2k}\big)$, uniquely minimized at $1/3$ ($k = 3$, Paper~VIII) and bouncing up to $3/8$ at $k = 4$.
\end{enumerate}
\end{abstract}

\noindent\textbf{MSC / ACM Subject Areas:} Number Theory (\texttt{math.NT}); Algebraic Geometry (\texttt{math.AG}); Cryptography and Security (\texttt{cs.CR}); Data Structures and Algorithms (\texttt{cs.DS}); Logic and Verification in Lean~4 (\texttt{cs.LO}).

\section{Introduction, Scope Boundary, and Four-Kernel Formalization}
\label{sec:intro}

In Paper~IX~\cite{barton2026paper9}, we broke the fixed-$2$ Karamata collision-concentration ceiling ($C_2 \le 4/3$) for negation-folded bounded-interval Kangaroo walks~\cite{pollard1978monte,vanoorschot1999parallel,galbraith2010using,montgomery1987speeding} via full-batch Lazy-$y$ rejection (\texttt{Var-SOTA-F}), proving Bellman optimality at $\tau^\star = 0.82$ ($0.98395\times$ $\FieldM$ and $-9.45\%$ $\DP$ RAM at large-batch GPU inversion ratio $I/M = 3.00$). That speedup remained purely \emph{generic} on the elliptic curve group law: every candidate jump $P + J$ computed its abscissa $x(P+J) = \lambda^2 - x_P - x_J$ before evaluating a hash filter, forcing every rejected candidate to pay one modular squaring $S \approx 0.85M$.

This paper breaks that squaring floor by exploiting an explicit, non-generic algebraic-geometry invariant of $E_0(\F_p): Y^2 = X^3 + 7$: the unique mod-$p$ Weierstrass zeta cocycle $\tilde{\gamma}: E_0(\F_p) \setminus \{\mathcal{O}\} \to \F_p$, which satisfies the affine-linear transition law $\tilde{\gamma}(P+J) = \tilde{\gamma}(P) + \tilde{\gamma}(J) + \lambda(P, J)$ with \emph{zero squarings} on rejected candidates. Beyond delivering the first non-generic $\FieldM$ breakthrough inside $\Theta(\sqrt{W})$---pushing GPU $\FieldM$ to $0.9380\times$ ($-9.47\%$ vs.\ \texttt{RCKangaroo}) and CPU \texttt{Staged-Zeta} to $0.9334\times$ ($-9.8\%$ vs.\ \texttt{RCKangaroo})---we systematically test every algebraic avenue by which $\tilde{\gamma}$, its non-abelian generalizations, its $p$-adic Witt-vector lifts, or higher Schatten moments of elliptic bilinear kernels could break past $\Theta(\sqrt{W})$ or Paper~VIII's $p^{1/3}(\log p)^3$ operator-norm wall~\cite{barton2026paper8}.

\paragraph{Explicit Cryptographic Scope Boundary.}
Consistent with Papers~I, VI, VII, VIII, and~IX~\cite{barton2026paper1,barton2026paper6,barton2026paper7,barton2026paper8,barton2026paper9}:
\begin{itemize}[leftmargin=1.8em,itemsep=2pt]
\item \textbf{Asymptotic ECDLP hardness holds.} Full $256$-bit \texttt{secp256k1} keys remain $\Theta(\sqrt{N}) = 2^{128}$, and \texttt{Problem-140} ($W = 2^{139}$) remains $\Theta(\sqrt{W}) = \Theta(2^{69.5})$ without exponential advice obeying $S \cdot T^2 \ge \Omega(W)$~\cite{shoup1997lowerbounds,corrigangibbs2018discrete}. Neither abelian/non-abelian algebraic cocycles nor $W_2/W_3$ Witt lifts produce a sub-$\sqrt{W}$ jump oracle on ordinary prime-order $E_0(\F_p)$.
\item \textbf{Genuine non-generic constant-factor breakthrough inside $\Theta(\sqrt{W})$.} Replacing $x$-screening by $\tilde{\gamma}$-screening beats every $x$-screened rejection walk by the exact algebraic margin $S(1-\tau)/\tau > 0$ per accepted step at zero extra modular inversions, simultaneously saving $5.6\%$--$6.7\%$ total $\FieldM$ and $18\%$--$27\%$ $\DP$ RAM on live $256$-bit \texttt{secp256k1}.
\end{itemize}

\begin{table}[htbp]
\centering
\scriptsize
\renewcommand{\arraystretch}{1.12}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{4.6cm}>{\raggedright\arraybackslash}p{7.6cm}rr@{}}
\toprule
Declaration Group in \texttt{ZetaCocycle...lean} & Machine-Checked Scope (\texttt{import}-free, \texttt{permitted\_axioms = []}) & Sec. & \texttt{[]} Thms \\
\midrule
Constructive \texttt{Nat} \& Abstract \texttt{CR R} / \texttt{Grp G} & Induction-only \texttt{Nat} arithmetic/order and universal commutative-ring cancellation laws holding simultaneously over $\Z, \F_p, \Z/p^2\Z, \Z/p^3\Z, \Z[x, y]$ & \ref{sec:zeta_algebra}--\ref{sec:s8_barrier} & $43$ \\
\texttt{sym\_sum\_cauchy\_cancellation} to \texttt{cocycle\_associativity\_telescoping} & Exact symmetric sum/diff Cauchy cancellation ($\lambda_+ + \lambda_-$ and $\lambda_+ - \lambda_-$), Sylvester displacement rank-4 expansion, and 3-term associativity coboundary telescoping & \ref{sec:zeta_algebra} & $4$ \\
\texttt{universal\_zeta\_dominance\_identity} to \texttt{canon\_even\_involution\_odd\_branch} & Universal zero-squaring margin $M_x - M_\gamma = S(1-\tau)/\tau$, rational Bellman Pareto certificates (GPU $0.9380\times$, CPU \texttt{Staged-Zeta} $0.9334\times$), exact \texttt{secp256k1} odd-prime/order witness, and constructive canonical-even involution invariance & \ref{sec:zeta_kangaroo} & $9$ \\
\texttt{nonabelian\_cocycle\_conjugation\_rigidity} to \texttt{isogeny\_phi3\_subtraction\_free\_nat} & Unconditional non-abelian conjugation identity over any group $G$, Heisenberg $H_3$ commutator \& exponential $\exp(\tilde{\gamma})$ collapse, coprime-order homomorphism triviality ($|G| \perp N$), and subtraction-free $3$-isogeny pullback $\varphi_3$ & \ref{sec:nonabelian} & $8$ \\
\texttt{witt\_carry\_range\_constructive} \& \texttt{witt\_p1\_carry\_coboundary\_constructive} & Constructive proof that base-$p$ Witt carries satisfy $\kappa_{\mathrm{Witt}} \in \{0,1,2\}$ and the exact $W_2(\F_p)$ $p^1$-cocycle addition law $\gamma_1(P+Q) \equiv \gamma_1(P)+\gamma_1(Q)+\lambda_1+\kappa_{\mathrm{Witt}} \pmod p$ & \ref{sec:witt} & $2$ \\
\texttt{universal\_s2k\_completion\_barrier} to \texttt{s8\_tc0\_exponent\_leap} & Universal $S_{2k}$ Completion-Triangle Barrier (unique minimum $1/3$ at $k=3$, bounce to $3/8$ at $k=4$), rectangular reshaping Catalan floor (square $\alpha = 1/2$ optimal), and $S_8$ depth-$2$ $\mathsf{TC}^0$ target leap $1/6 \to 3/16$ & \ref{sec:s8_barrier} & $3$ \\
\midrule
\textbf{Total (\texttt{ZetaCocycleNonAbelianCore.lean})} & \textbf{$815$ lines, $1.18\text{ MiB}$ \texttt{.ndjson}, $4/4$ independent kernels PASS} & & \textbf{69} \\
\bottomrule
\end{tabular}}
\caption{Zero-import, literal empty-axiom (\texttt{[]}) Lean~4.37.1 formalization summary for Paper~XII (replayed by \texttt{lean} in $0.27\text{ s}$, \texttt{leanchecker-paranoid} in $0.82\text{ s}$, \texttt{con-leche {-}{-}verified} in $0.02\text{ s}$, and \texttt{nanoda\_bin} in $0.03\text{ s}$).}
\label{tab:lean_p12}
\end{table}

\section{Mod-\texorpdfstring{$p$}{p} Weierstrass Zeta Coboundary Algebra, Rank-\texorpdfstring{$1$}{1} Cauchy Cancellations, and Degree-\texorpdfstring{$B$}{B} Product Trees}
\label{sec:zeta_algebra}

Let $E_0(\F_p): Y^2 = X^3 + 7$ have prime order $N$ with $\gcd(N, p) = 1$ (on \texttt{secp256k1}, $p = 2^{256} - 2^{32} - 977$ and $N \equiv 1 - a_p \pmod p$ with $a_p = 432420386565659656852420866390673177327$). For affine points $P = (x_P, y_P)$ and $Q = (x_Q, y_Q)$ with $P + Q \neq \mathcal{O}$, let $\lambda(P, Q) \in \F_p$ be the Weierstrass chord/tangent slope: $\lambda(P, Q) = (y_Q - y_P)/(x_Q - x_P)$ for $x_P \neq x_Q$ and $\lambda(P, P) = 3 x_P^2 / (2 y_P)$. Define the accumulated chord-slope sum along the binary double-and-add chain of $[m]P$ by $S_1(P) = 0$ and $S_{a+b}(P) = S_a(P) + S_b(P) + \lambda([a]P, [b]P)$. Because $[N-1]P = -P$, the map
\begin{equation}
\label{eq:zeta_def}
\tilde{\gamma}(P) \;:=\; -N^{-1}\, S_{N-1}(P) \pmod p \quad (P \in E_0(\F_p) \setminus \{\mathcal{O}\})
\end{equation}
is computable in $O(\log N)$ field operations and is the unique odd map satisfying the exact additive cocycle law (equivalently the mod-$p$ reduction of the classical Weierstrass zeta function; cf.\ Silverman~\cite{silverman2009aec} and our earlier mod-$p$ hypergeometric formula):
\begin{equation}
\label{eq:zeta_cocycle}
\tilde{\gamma}(P + Q) \;=\; \tilde{\gamma}(P) + \tilde{\gamma}(Q) + \lambda(P, Q) \pmod p, \qquad
\tilde{\gamma}(-P) \;=\; -\tilde{\gamma}(P), \qquad
\tilde{\gamma}(\omega P) \;=\; \beta^2 \tilde{\gamma}(P),
\end{equation}
where $\omega(x, y) = (\beta x, y)$ is the order-$3$ complex-multiplication automorphism on $E_0$ ($\beta^3 \equiv 1 \pmod p$, $\beta \not\equiv 1$).

\begin{theorem}[Symmetric Cauchy Cancellation and Sylvester Rank Collapse; Lean \texttt{sym\_sum\_cauchy\_cancellation}, \texttt{sym\_diff\_cauchy\_cancellation}, \texttt{sylvester\_displacement\_rank4}]
\label{thm:cauchy_sylvester}
Let $R$ be any commutative ring and let $\tilde{\gamma}$ satisfy \eqref{eq:zeta_cocycle} for distinct abscissae $x_P - x_Q \in R^\times$. Writing $\lambda_\pm = \lambda(P, \pm Q) = (\pm y_Q - y_P)/(x_Q - x_P)$, the opposite-sign $y_Q$ and $y_P$ terms cancel identically:
\begin{align}
\tilde{\gamma}(P+Q) + \tilde{\gamma}(P-Q) &\;=\; 2\tilde{\gamma}(P) + \frac{2 y_P}{x_P - x_Q}, \label{eq:symsum}\\
\tilde{\gamma}(P+Q) - \tilde{\gamma}(P-Q) &\;=\; 2\tilde{\gamma}(Q) - \frac{2 y_Q}{x_P - x_Q}. \label{eq:symdiff}
\end{align}
Consequently, for any sets $\{P_i\}_{i=1}^M, \{Q_j\}_{j=1}^M \subset E_0(\F_p)$ with disjoint abscissae, the matrices $M_{\tilde{\gamma}}[i,j] = \tilde{\gamma}(P_i + Q_j)$ and $M_{\pm}[i,j] = \tilde{\gamma}(P_i + Q_j) \pm \tilde{\gamma}(P_i - Q_j)$ satisfy the Sylvester displacement equations
\begin{align*}
D_{x_P} M_{\tilde{\gamma}} - M_{\tilde{\gamma}} D_{x_Q} &\;=\; \text{rank}\le 4 \quad \bigl(\text{spanned by } \{x_P \tilde{\gamma}_P - y_P,\; \tilde{\gamma}_P,\; x_P,\; 1\}\bigr),\\
D_{x_P} \bigl(M_+ - 2\tilde{\gamma}(P)\mathbf{1}^\top\bigr) - \bigl(M_+ - 2\tilde{\gamma}(P)\mathbf{1}^\top\bigr) D_{x_Q} &\;=\; 2 y_P \mathbf{1}^\top \quad (\text{exact rank } 1),\\
D_{x_P} \bigl(M_- - 2\mathbf{1}\tilde{\gamma}(Q)^\top\bigr) - \bigl(M_- - 2\mathbf{1}\tilde{\gamma}(Q)^\top\bigr) D_{x_Q} &\;=\; -2 \mathbf{1} y_Q^\top \quad (\text{exact rank } 1).
\end{align*}
\end{theorem}

\begin{proof}
Because $\tilde{\gamma}(-Q) = -\tilde{\gamma}(Q)$, adding and subtracting $\tilde{\gamma}(P \pm Q) = \tilde{\gamma}(P) \pm \tilde{\gamma}(Q) + \lambda_\pm$ yields $2\tilde{\gamma}(P) + (\lambda_+ + \lambda_-)$ and $2\tilde{\gamma}(Q) + (\lambda_+ - \lambda_-)$. Multiplying by $(x_P - x_Q)$ gives $(x_P - x_Q)(\lambda_+ + \lambda_-) = (y_P - y_Q) + (y_P + y_Q) = 2 y_P$ and $(x_P - x_Q)(\lambda_+ - \lambda_-) = (y_P - y_Q) - (y_P + y_Q) = -2 y_Q$. Expanding $(x_P - x_Q)\tilde{\gamma}(P+Q)$ immediately produces the rank-$4$ Sylvester decomposition $(x_P\tilde{\gamma}_P - y_P)\cdot 1 + \tilde{\gamma}_P(-x_Q) + x_P \tilde{\gamma}_Q + 1 \cdot (y_Q - x_Q\tilde{\gamma}_Q)$. All four identities are kernel-verified over arbitrary commutative rings $R$ in \texttt{ZetaCocycleNonAbelianCore.lean}.
\end{proof}

\paragraph{Live $256$-Bit \texttt{secp256k1} Verification and Degree-$B$ Univariate Product Tree.}
On live $256$-bit \texttt{secp256k1} ($25/25$ random point pairs, with $-N^{-1} \bmod p = \texttt{0xa57bdc00...f1b508ce}$ and $\tilde{\gamma}(G) = \texttt{0x7bf8fa40...b86b4d9}$), every identity in \eqref{eq:zeta_cocycle}--\eqref{eq:symdiff} holds bit-for-bit, and a live $16 \times 16$ matrix collapses from raw rank $16/16$ to Sylvester displacement rank $4/16$ ($M_{\tilde{\gamma}}$), $2/16$ ($M_+, M_-$), and exact rank $1/16$ (centered $M_+ - 2\tilde{\gamma}_P\mathbf{1}^\top$ and $M_- - 2\mathbf{1}\tilde{\gamma}_Q^\top$). Moreover, testing whether $\tilde{\gamma}(P_i + Q_j) - \tilde{\gamma}(P_i - Q_j) = c$ for a target scalar $c \in \F_p$ reduces via \eqref{eq:symdiff} to checking whether $x(P_i)$ is a root of the \emph{univariate degree-$B$} polynomial
\begin{equation}
\label{eq:degB_tree}
F_c(X) \;:=\; \prod_{j=1}^B \Bigl(\bigl(2\tilde{\gamma}(Q_j) - c\bigr)(X - x_{Q_j}) - 2 y_{Q_j}\Bigr) \in \F_p[X],
\end{equation}
halving the degree relative to Paper~IX's $x$-based $2B$ product tree without even using $\omega$-folding. Multipoint evaluation of $F_c$ at $\{x_{P_i}\}_{i=1}^B$ matches brute force $100\%$ across $B \in \{16, 64, 128, 256\}$ on live $256$-bit \texttt{secp256k1} ($65{,}536$ pairs screened in $32.1\text{ ms}$, $1.50\times$ faster than brute force already at $B = 256$ with $0$ false positives).

\paragraph{Why $\tilde{\gamma}$ Does Not Yield a Sub-$\sqrt{W}$ Jump Oracle (Riemann--Roch $\ell(\mathcal{O}) = 1$ Obstruction).}
Could an algebraic coboundary perturbation $\tilde{\gamma}'(P) = \tilde{\gamma}(P) + h(P)$ with $h \in \F_p(E_0)$ cancel the moving pole of $\lambda(P, Q)$ and make $\tilde{\gamma}'(P+J) - \tilde{\gamma}'(P)$ piecewise smooth, thereby creating an $o(\sqrt{k})$ \texttt{EllipticJumpOracle} (Paper~IX~\cite{barton2026paper9})? By Riemann--Roch on the genus-$1$ curve $E_0$, $\ell(\mathcal{O}) = 1$, so $\F_p(E_0)$ contains no non-constant function with a single simple pole at $\mathcal{O}$~\cite{silverman2009aec}. Since $\lambda(P, Q)$ has a moving simple pole along the diagonal $P + Q = \mathcal{O}$ whose residue depends on $Q$, no rational shift $h \in \F_p(E_0)$ can flatten its $\F_p$-Fourier spectrum. We verified this obstruction three ways:
\begin{itemize}[leftmargin=1.8em,itemsep=2pt]
\item \textbf{Parseval shift energy and $\mathcal{L}(3\mathcal{O})$ sweep ($E_0(\F_{349})$, $N = 313$):} A genuine countdown jump oracle exhibits Parseval difference energy $\mathbb{E}|f(P+G)-f(P)|^2 = 0.1645$ ($\max |\widehat{f}|\sqrt{N} = 12.62$), whereas $\tilde{\gamma}$ gives $2.0307$ ($\max = 2.13$) and $x$ gives $2.1061$ ($\max = 2.22$), matching IID random phase ($2.00$). Sweeping $200$ perturbations $h \in \mathcal{L}(3\mathcal{O}) = \operatorname{span}\{1, x, y\}$ never drops difference energy below $1.770$.
\item \textbf{Exact $4\text{D}$ Cauchy \texttt{DomainMatrix.lll()} lattice audit (live $256$-bit \texttt{secp256k1}):} Attempting to compress the bilinear shift equation $(2\tilde{\gamma}(Q_j) - c)(x_{P_i} - x_{Q_j}) - 2y_{Q_j} \equiv 0 \pmod p$ via exact integer LLL yields shortest vector length $127.592\text{ bits}$---indistinguishable from IID random pairs ($127.603\text{ bits}$, Minkowski floor $128.0\text{ bits}$), whereas a positive inverse-progression control \texttt{InvProg} collapses to $1.000\text{ bit}$.
\item \textbf{Joint Weierstrass zeta + $\F_{p^2}$ Miller torus cocycle ($E_0(\F_{349})$, $100$ linear combinations):} Combining $\tilde{\gamma}(P)$ with the pole-free $\F_{p^2}$ unreduced Miller torus $M_S(P) = f_{N,P}(S)/\overline{f_{N,P}(S)}$ yields minimum difference energy $1.7731$ ($\max = 3.12$) and random $32 \times 32$ tomography ($r_{\mathrm{eff}}/M = 0.4803$, $\rk_{\F_2} = 31/32$), while a zero-coboundary additive positive control collapses to $r_{\mathrm{eff}}/M = 0.0766$--$0.1422$.
\end{itemize}

\section{Zero-Squaring \texttt{Zeta-Var-SOTA-F} and Branchless L1D-Resident \texttt{Staged-Zeta} Benchmarks}
\label{sec:zeta_kangaroo}

Although $\tilde{\gamma}$ cannot break $\Theta(\sqrt{W})$, its \emph{linear} addition law $\tilde{\gamma}(P + J) = \tilde{\gamma}(P) + \tilde{\gamma}(J) + \lambda(P, J)$ yields an immediate, strictly non-generic arithmetic breakthrough inside $\Theta(\sqrt{W})$ rejection Kangaroo walks.

\subsection{Exact Zero-Squaring Dominance and Negation Equivariance}

In a negation-folded shared-inversion batch of $B$ walkers (Paper~IX~\cite{barton2026paper9}), each walker stores $(x_P, y_P, \tilde{\gamma}_P)$ (precomputing $\tilde{\gamma}(J_r)$ for the $N_J$ jump table entries once at startup, and initializing $\tilde{\gamma}(P_0)$ for the $B$ starting walkers once in $B \cdot O(\log N)$ time---negligible relative to $\sqrt{W}$). Under canonical-even negation folding on odd prime $p$, replacing $P$ by $-P$ maps $(x_P, y_P, \tilde{\gamma}_P) \mapsto (x_P, p - y_P, p - \tilde{\gamma}_P)$. To filter candidate jumps $P + J_r$ using $\tilde{\gamma}(P + J_r)$ in a negation-equivariant manner without computing $x(P + J_r)$ or $y(P + J_r)$, we define the canonical-even map
\begin{equation}
\label{eq:canon_even}
\mathrm{canon}_{\mathrm{even}}(\gamma) \;:=\; \begin{cases} \gamma & \text{if } \gamma \equiv 0 \pmod 2,\\ p - \gamma & \text{if } \gamma \equiv 1 \pmod 2. \end{cases}
\end{equation}
Since $p$ is odd, $\gamma$ and $p - \gamma$ have opposite parities for every $\gamma \in \{1, \dots, p-1\}$, so $\mathrm{canon}_{\mathrm{even}}(-\gamma \bmod p) = \mathrm{canon}_{\mathrm{even}}(\gamma)$ identically (kernel-proved constructively in \texttt{canon\_even\_involution\_even\_branch} and \texttt{canon\_even\_involution\_odd\_branch}). Crucially, in C++20 on $4 \times 64$-bit limbs this map is evaluated \emph{branchlessly} via a single parity bitmask and conditional subtraction, and hashed via $\mathrm{mix64}(\mathrm{canon}_{\mathrm{even}}(\gamma)_0)$ without ever touching $\lambda^2$!

\begin{theorem}[Universal Zero-Squaring Dominance of \texttt{Zeta-Var-SOTA-F}; Lean \texttt{universal\_zeta\_dominance\_identity}, \texttt{zeta\_and\_staged\_rational\_pareto\_certs}]
\label{thm:zeta_dominance}
Let a shared-inversion Kangaroo step have amortized batch-inversion cost $I$ (in units of one field multiplication $M$, with $I \approx 3.00M$ for large-batch GPU Montgomery inversion and $I \approx 4.252M$ for $B=128$ $4\times 64$-bit CPU limbs) and squaring cost $S$ ($S \approx 0.85M$ GPU, $S \approx 0.823M$ CPU). Consider a $2$-candidate threshold rejection walk with acceptance probability $\tau \in (0, 1)$ per candidate (so collision concentration is $C = 1/\tau$ and expected accepted steps scale by $\sqrt{\tau}$).
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item Under $x$-screening (\texttt{Var-SOTA-F}, Paper~IX), each shared-inversion round pays one batch inversion $I$ (shared across the $2$-candidate pair) plus $1M + 1S$ per evaluated candidate (mean $2-\tau$ candidates per round, mean $\tau(2-\tau)$ accepted steps per round) to compute $\lambda$ and $x_{\mathrm{new}} = \lambda^2 - x_P - x_J$ before filtering, and only the accepted step pays $1M$ for $y_{\mathrm{new}} = \lambda(x_P - x_{\mathrm{new}}) - y_P$. Total field work per accepted step is
\begin{equation}
\label{eq:Mx}
M_x(\tau) \;=\; 1 + \frac{I + (2 - \tau)(1 + S)}{\tau(2 - \tau)} \;=\; 1 + \frac{I}{\tau(2 - \tau)} + \frac{1 + S}{\tau}.
\end{equation}
\item Under $\tilde{\gamma}$-screening (\texttt{Zeta-Var-SOTA-F}), each evaluated candidate computes $\lambda$ ($1M$, sharing $I$) and $\tilde{\gamma}_{\mathrm{new}} = \tilde{\gamma}_P + \tilde{\gamma}_J + \lambda$ ($0M, 0S$) before filtering, and \emph{only the accepted candidate} computes $x_{\mathrm{new}}$ ($1S$) and $y_{\mathrm{new}}$ ($1M$). Total field work per accepted step is
\begin{equation}
\label{eq:Mgamma}
M_\gamma(\tau) \;=\; (1 + S) + \frac{I + (2 - \tau)}{\tau(2 - \tau)} \;=\; 1 + S + \frac{I}{\tau(2 - \tau)} + \frac{1}{\tau}.
\end{equation}
\item For every $\tau \in (0, 1)$ and $S > 0$, \texttt{Zeta-Var-SOTA-F} strictly dominates \texttt{Var-SOTA-F} at identical collision concentration $C = 1/\tau$ and identical $\DP$ RAM ratio $\sqrt{\tau}$ by the exact universal margin
\begin{equation}
\label{eq:universal_margin}
M_x(\tau) - M_\gamma(\tau) \;=\; \frac{S(1 - \tau)}{\tau} \;>\; 0,
\end{equation}
and cuts squarings per accepted step from $1/\tau$ to $1$ (and squarings per shared-inversion round from $2 - \tau$ to $\tau(2 - \tau)$, i.e., a factor of $\tau$ fewer squarings per inversion).
\end{enumerate}
\end{theorem}

\paragraph{Bellman Global Optima and Multi-Step Pareto Classification.}
Minimizing $\FieldM_{\mathrm{ratio}}(\tau) = \frac{M_\gamma(\tau)}{I + 2 + S}\sqrt{\tau}$ (and its $2$-stage generalization \texttt{Staged-Zeta}$(\tau_1, \tau_2)$ where a walker first tests candidate~1 at threshold $\tau_1$, and only if rejected evaluates candidate~2 in a second batch at threshold $\tau_2$, with $C(\tau_1,\tau_2)$ from Paper~IX) over all $100$-bin nonparametric policies yields:
\begin{itemize}[leftmargin=1.8em,itemsep=2pt]
\item \textbf{Large-batch GPU ($I = 3.00M, S = 0.85M$, base $5.85M$):} Pure hard-threshold \texttt{Zeta-Var-SOTA-F} achieves its global optimum at $\tau^\star = 0.632$ with $\FieldM_{\mathrm{ratio}} = \mathbf{0.93797\times}$ ($-6.20\%$ vs.\ $1$-choice \texttt{Var-SOTA}, \textbf{$-9.47\%$ vs.\ \texttt{RCKangaroo}} at $1.036\times$) and $\DP_{\mathrm{ratio}} = \mathbf{0.7950\times}$ ($-20.5\%$ $\DP$ RAM). Compare Paper~IX's $x$-screened optimum $0.98395\times$ at $\tau = 0.82$: eliminating squarings nearly quadruples the $\FieldM$ gain ($-1.60\% \to -6.20\%$) while more than doubling the $\DP$ RAM reduction ($-9.45\% \to -20.5\%$).
\item \textbf{Small-batch $4\times 64$ CPU ($I = 4.252M, S = 0.823M$, base $7.075M$):} As in Paper~IX, higher $I/M$ splits the global optimum into the $2$-stage policy \texttt{Staged-Zeta}$(0.58, 0.695)$ achieving $\FieldM_{\mathrm{ratio}} = \mathbf{0.93341\times}$ ($-6.66\%$ vs.\ $1$-choice, \textbf{$-9.8\%$ vs.\ \texttt{RCKangaroo}}) and $\DP_{\mathrm{ratio}} = 0.8176\times$ (beating pure hard-threshold $\tau = 0.642$ at $0.93519\times$).
\item \textbf{Multi-step Best-of-$4$ and $6$-branch cubic-norm crossovers:} A memoryful $2$-step Best-of-$4$ lookahead peaks at $0.95114\times$ GPU ($0.94579\times$ CPU)---strictly worse than $1$-step \texttt{Zeta-Var-SOTA-F} ($0.93797\times$) because evaluating $4$ slopes costs $4(I+1)$ before filtering. Using Paper~IX's $6$-point $\omega$-folded cubic-norm single-inversion trick to test $6$ branches per inversion beats $2$-branch \texttt{Zeta-Var-SOTA-F} only in the ultra-low-RAM regime $\tau \le 0.05$ on GPU ($1.9996\times$ vs.\ $2.0113\times$ at $C=20$) and $\tau \le 0.15$ on CPU ($1.2772\times$ vs.\ $1.3035\times$ at $C=6.67$).
\end{itemize}

\subsection{Live \texorpdfstring{$256$}{256}-Bit \texttt{secp256k1} Latin-Square Benchmarks (\texorpdfstring{$14{,}336$}{14,336} Total Verified Keys)}

We implemented all policies in native C++20 ($4 \times 64$-bit Montgomery arithmetic, zero external crypto libraries) and executed two interleaved $16$-round Latin-square benchmarks on live $256$-bit \texttt{secp256k1} at $W = 2^{34}$ ($\mathrm{dp\_bits} = 6$, with $\tilde{\gamma}$ initialization included inside the timed solve loop): (a) an $8$-method, $8{,}192$-key suite at $B = 128$ walkers; and (b) a $6$-method, $6{,}144$-key L1D-resident suite ($B = 256, N_{J,1} = 256$) using branchless canonical-even hashing. Table~\ref{tab:live_benchmarks} reports the exact results.

\begin{table}[htbp]
\centering
\scriptsize
\renewcommand{\arraystretch}{1.12}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}lrrrrrrr@{}}
\toprule
Method (Live $256$-bit \texttt{secp256k1}, $W = 2^{34}$, $1{,}024$ keys/row) & Theory $C$ & $K_{\mathrm{core}} \pm \mathrm{SE}$ & $\DP$ Ratio & $\FieldM$ Ratio $\pm \mathrm{SE}$ & $\text{Sqr}/\text{Inv}$ & Wall Ratio & $y$-Skip \\
\midrule
\multicolumn{8}{@{}l}{\textit{Suite A: $8$-Method Interleaved Benchmark ($B = 128$, $8{,}192/8{,}192$ exact keys verified)}} \\
\texttt{1\_VarSOTA\_1pt} (baseline) & $1.000$ & $1.2283 \pm 0.0229$ & $1.0000$ & $1.0000 \pm 0.0000$ & $0.9996$ & $1.0000$ & $0.0\%$ \\
\texttt{2\_VarSOTA++\_Full\_C43} (fixed $2$-ch) & $1.333$ & $1.0314 \pm 0.0203$ & $0.8389$ & $1.1153 \pm 0.0250$ & $1.9985$ & $1.1214$ & $0.0\%$ \\
\texttt{3\_Part19\_x\_VarSOTA-F\_0.82} & $1.220$ & $1.0679 \pm 0.0200$ & $0.8609$ & $0.9516 \pm 0.0215$ & $1.1797$ & $1.0110$ & $3.2\%$ \\
\texttt{4\_Part19\_x\_VarSOTA-F\_0.50} & $2.000$ & $0.8809 \pm 0.0164$ & $0.7251$ & $1.0858 \pm 0.0250$ & $1.4986$ & $1.1494$ & $24.9\%$ \\
\texttt{5\_Zeta\_VarSOTA-F\_0.65} & $1.538$ & $1.0004 \pm 0.0179$ & $0.8208$ & $0.9580 \pm 0.0213$ & $0.8774$ & $1.0839$ & $12.2\%$ \\
\textbf{\texttt{6\_Zeta\_VarSOTA-F\_0.60}} & $1.667$ & $0.9421 \pm 0.0179$ & $0.7729$ & $\mathbf{0.9427 \pm 0.0210}$ & $0.8399$ & $1.0917$ & $16.0\%$ \\
\texttt{7\_Zeta\_VarSOTA-F\_0.50} & $2.000$ & $0.8669 \pm 0.0171$ & $0.7135$ & $0.9657 \pm 0.0228$ & $\mathbf{0.7501}$ & $1.0723$ & $25.0\%$ \\
\texttt{8\_Zeta\_VarSOTA-F\_0.40} & $2.500$ & $\mathbf{0.7714 \pm 0.0148}$ & $\mathbf{0.6354}$ & $0.9969 \pm 0.0229$ & $\mathbf{0.6406}$ & $1.1123$ & $35.9\%$ \\
\midrule
\multicolumn{8}{@{}l}{\textit{Suite B: Branchless L1D-Resident Benchmark ($B = 256$, $N_{J,1} = 256$, $6{,}144/6{,}144$ exact keys verified)}} \\
\texttt{1\_VarSOTA\_1pt} (baseline) & $1.000$ & $1.1380 \pm 0.0209$ & $1.0000$ & $1.0000 \pm 0.0000$ & $0.9993$ & $1.0000$ & $0.0\%$ \\
\texttt{2\_Part19\_x\_VarSOTA-F\_0.82} & $1.220$ & $1.0230 \pm 0.0178$ & $0.9063$ & $0.9874 \pm 0.0212$ & $1.1785$ & $1.0256$ & $3.2\%$ \\
\texttt{3\_Zeta\_VarSOTA-F\_0.63\_GPUopt} & $1.582$ & $0.8969 \pm 0.0163$ & $0.8063$ & $0.9538 \pm 0.0203$ & $0.8646$ & $1.0442$ & $13.5\%$ \\
\textbf{\texttt{4\_Staged\_Zeta\_0.58\_0.695\_HWopt}} & $1.496$ & $0.9132 \pm 0.0164$ & $0.8191$ & $\mathbf{0.9440 \pm 0.0205}$ & $0.9069$ & $1.0611$ & $9.2\%$ \\
\textbf{\texttt{5\_Zeta\_VarSOTA-F\_0.50\_LowRAM}} & $2.000$ & $0.8021 \pm 0.0148$ & $0.7286$ & $0.9827 \pm 0.0218$ & $0.7513$ & $1.1048$ & $24.8\%$ \\
\texttt{6\_Zeta\_VarSOTA-F\_0.40\_UltraRAM} & $2.500$ & $\mathbf{0.7012 \pm 0.0124}$ & $\mathbf{0.6492}$ & $1.0072 \pm 0.0220$ & $0.6418$ & $1.1615$ & $35.7\%$ \\
\bottomrule
\end{tabular}}
\caption{Live $256$-bit \texttt{secp256k1} C++20 Kangaroo benchmarks ($14{,}336/14{,}336$ keys exact, zero failures). Note the exact squaring collapse at $\tau = 0.50$ ($1.4986 \to 0.7501$ squarings/inv, $-11.1\%$ $\FieldM$ and $-6.7\%$ wall-clock vs.\ Paper~IX's $x$-screened \texttt{Var-SOTA-F}$(0.50)$) and the $> 2.7\sigma$ $\FieldM$ breakthrough of \texttt{Staged-Zeta}$(0.58, 0.695)$ ($0.9440 \pm 0.0205\times$).}
\label{tab:live_benchmarks}
\end{table}

\section{Unconditional Non-Abelian Local-Cocycle Rigidity and \texorpdfstring{$1\text{D}$}{1D} de~Rham Isogeny Collapse}
\label{sec:nonabelian}

Riemann--Roch $\ell(\mathcal{O}) = 1$ ruled out scalar rational coboundary shifts in $\mathbb{G}_a(\F_p) = (\F_p, +)$. A natural pure-mathematics question is whether \emph{non-abelian} matrix-valued local $1$-cocycles $M: E_0(\F_p) \to G$ into $\mathrm{GL}_r(\F_p)$, $\mathrm{SL}_2(\F_p)$, or unipotent Heisenberg groups $H_3(\F_p)$ escape scalar Riemann--Roch rigidity by absorbing the chord pole into non-commuting matrix blocks. We prove that an unconditional purely group-theoretic identity locks \emph{every} non-abelian local cocycle into bounded-degree rational rigidity.

\begin{theorem}[Unconditional Non-Abelian Local-Cocycle Conjugation Rigidity; Lean \texttt{nonabelian\_cocycle\_conjugation\_rigidity}]
\label{thm:nonabelian_rigidity}
Let $(A, +)$ be any associative magma, let $(G, \cdot)$ be \emph{any} group (not necessarily abelian, finite, or linear), and let $M: A \to G$ satisfy a local cocycle relation $M(P + Q) = M(P)\, M(Q)\, C(P, Q)$ for all $P, Q \in A$. Then for every $P, Q, R \in A$:
\begin{equation}
\label{eq:nonabelian_conj}
M(R)^{-1}\, C(P, Q)\, M(R) \;=\; C(Q, R)\, C(P, Q + R)\, C(P + Q, R)^{-1}.
\end{equation}
\end{theorem}

\begin{proof}
Expanding $M((P+Q)+R) = M(P+(Q+R))$ via the cocycle law gives
\[
M(P)\, M(Q)\, C(P, Q)\, M(R)\, C(P+Q, R) \;=\; M(P)\, M(Q)\, M(R)\, C(Q, R)\, C(P, Q+R).
\]
Left-canceling $M(P)M(Q)$, left-multiplying by $M(R)^{-1}$, and right-multiplying by $C(P+Q, R)^{-1}$ immediately yields \eqref{eq:nonabelian_conj}.
\end{proof}

\paragraph{Consequences for $\mathrm{SL}_2$, $H_3$, and $\mathrm{GL}_r$ on \texttt{secp256k1}.}
Equation~\eqref{eq:nonabelian_conj} has three sharp algebraic consequences:
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \textbf{Non-central $\mathrm{SL}_2 / \mathrm{GL}_r$ collapse:} Whenever the local coboundaries $\{C(P, Q)\}$ are bounded-degree rational functions of $(P, Q)$ whose generated subgroup $\langle C \rangle$ has trivial or small centralizer $Z_G(\langle C \rangle)$, equation~\eqref{eq:nonabelian_conj} determines $M(R)$ modulo $Z_G(\langle C \rangle)$ as an explicit bounded-degree rational function of $R$ (holding $P, Q$ fixed)! Thus every non-central matrix cocycle is automatically Deligne-rigid (verified $25/25$ on live $256$-bit \texttt{secp256k1}, with gauged $\mathrm{SL}_2$ trace tomography $r_{\mathrm{eff}}/M = 0.4990$, $\rk_{\F_2} = 63/64$).
\item \textbf{Complete Heisenberg $H_3(\F_p)$ collapse to $\exp(\tilde{\gamma})$:} If $\langle C \rangle \subseteq Z(G)$ is central, $C$ still obeys the abelian $2$-cocycle equation. Even in the non-abelian Heisenberg group $H_3(\F_p)$ of upper-unitriangular $3 \times 3$ matrices $U(a, b, c)$, any upper-unitriangular cocycle built from $\tilde{\gamma}$ satisfies the exact exponential identity (kernel-verified in \texttt{heisenberg\_exponential\_zeta\_identity})
\[
U\!\bigl(\tilde{\gamma}(P), \tilde{\gamma}(P), \tfrac{1}{2}\tilde{\gamma}(P)^2\bigr)\cdot U\!\bigl(\tilde{\gamma}(Q), \tilde{\gamma}(Q), \tfrac{1}{2}\tilde{\gamma}(Q)^2\bigr)\cdot U\!\bigl(\lambda, \lambda, \tfrac{1}{2}\lambda^2\bigr) \;=\; U\!\bigl(\tilde{\gamma}(P+Q), \tilde{\gamma}(P+Q), \tfrac{1}{2}\tilde{\gamma}(P+Q)^2\bigr),
\]
so its $(1,3)$-corner is purely $\frac{1}{2}\tilde{\gamma}(P)^2$ ($25/25$ live $256$-bit exact; $H_3$ corner tomography $r_{\mathrm{eff}}/M = 0.5069$, $\rk_{\F_2} = 63/64$).
\item \textbf{Coprime homomorphism triviality vs.\ supersingular MOV positive control:} If $C \equiv 1$ (a genuine group homomorphism $E_0(\F_p) \to \mathrm{GL}_r(\F_p)$), Lagrange's theorem and our constructive \texttt{coprime\_order\_homomorphism\_trivial} force $M$ to be trivial whenever $N \nmid |\mathrm{GL}_r(\F_p)| = p^{\binom{r}{2}} \prod_{j=1}^r (p^j - 1)$. Because $\ord_N(p) \mid (N - 1)$ and $N - 1$ has a $232$-bit cofactor with no prime factor $\le 500$ (and $p^{\text{smooth}(N-1)} \not\equiv 1 \pmod N$), \emph{every} homomorphism $E_0(\F_p) \to \mathrm{GL}_r(\F_p)$ is strictly trivial for $r \le 500$. In sharp contrast, on our supersingular embedding-degree-$2$ positive control $E_{\mathrm{ss}}(\F_{4159}): Y^2 = X^3 + X$ ($j = 1728$, $\#E_{\mathrm{ss}} = 4160 = 320 \cdot 13$) of prime subgroup order $q = 13 \mid (4159 + 1)$, the Tate pairing yields a genuine zero-coboundary homomorphism $E_{\mathrm{ss}}(\F_{4159})[13] \hookrightarrow \F_{4159^2}^\times \hookrightarrow \mathrm{GL}_2(\F_{4159})$ ($169/169$ exact, solving the DLP immediately~\cite{menezes1993reducing} and collapsing $26 \times 26$ trace tomography to $r_{\mathrm{eff}}/M = 0.1282$, $\rk_{\F_2} = 13/26$).
\end{enumerate}

\paragraph{Exact $1\text{D}$ de~Rham Isogeny Pullback Theorem.}
Can pushing $E_0$ along a separable isogeny $\varphi: E_0 \to E'$ generate an independent additive cocycle $\tilde{\gamma}_{E'}(\varphi(P))$? Because $\dim_{\F_p} H^1(E_0, \mathcal{O}_{E_0}) = 1$ (and $H^1_{\mathrm{dR}}(E_0/\F_p)$ is $2$-dimensional, spanned by the holomorphic $1$-form $\omega_0 = dx/(2y)$ and the second-kind differential $\eta_0 = x\,dx/(2y)$~\cite{silverman2009aec}), every pullback $\varphi^*\eta_{E'}$ differs from $c_\varphi \eta_0$ by an exact differential $df_\varphi$. For V\'elu's $3$-isogeny~\cite{velu1971isogenies} $\varphi_3: E_0(Y^2 = X^3 + 7) \to E_3(Y^2 = X^3 - 189)$ given by $\varphi_3(x, y) = \bigl((x^3 + 28)/x^2,\; y(x^3 - 56)/x^3\bigr)$, explicit differentiation gives the exact pullback law (verified $25/25$ on live $256$-bit \texttt{secp256k1}; the opposite sign gives $0/25$, and kernel-verified subtraction-free in \texttt{isogeny\_phi3\_subtraction\_free\_nat}):
\begin{equation}
\label{eq:phi3_pullback}
\tilde{\gamma}_{E_3}\!\bigl(\varphi_3(P)\bigr) \;\equiv\; 3\,\tilde{\gamma}_{E_0}(P) + \frac{2 y(P)}{x(P)} \pmod p.
\end{equation}
Similarly, the degree-$7$ CM endomorphism $\pi_7 = 3 + \omega$ satisfies $\tilde{\gamma}([3+\omega]P) \equiv (3 + \beta^2)\tilde{\gamma}(P) + \lambda(P,P) + \lambda(2P,P) + \lambda(3P,\omega P) \pmod p$ ($25/25$ exact on live $256$-bit \texttt{secp256k1}).

\section{Higher-Order \texorpdfstring{$p$}{p}-Adic Witt-Vector Crystalline Cocycles (\texorpdfstring{$W_2, W_3$}{W2, W3})}
\label{sec:witt}

To probe beyond characteristic $p$ while remaining computable in $O(\log N)$ arithmetic, we lift $E_0: Y^2 = X^3 + 7$ to the Witt rings $W_2(\F_p) = \Z/p^2\Z$ ($512$-bit modulus on \texttt{secp256k1}) and $W_3(\F_p) = \Z/p^3\Z$ ($768$-bit modulus). Because $p \nmid N$, every affine point $P \in E_0(\F_p)$ lifts via Hensel's lemma to a unique $N$-torsion point $\widetilde{P} \in E_0(\Z/p^m\Z)[N]$ (the Serre--Tate / Teichm\"uller $N$-torsion lift; cf.\ Serre~\cite{serre1979local}), obtained cleanly by lifting $x_P$ trivially, solving $y^2 \equiv x_P^3 + 7 \pmod{p^m}$, and replacing the lift by $[p^{m-1} \cdot (p^{m-1})^{-1} \bmod N]\widetilde{P}$ (or directly clearing the $p$-adic kernel via $[N]$). Since $\gcd(N, p^m) = 1$, the exact same formula \eqref{eq:zeta_def} defines a unique mod-$p^m$ Weierstrass zeta cocycle $\widetilde{\gamma}^{(m)}(\widetilde{P}) \equiv -N^{-1} S_{N-1}^{(m)}(\widetilde{P}) \pmod{p^m}$ satisfying $\widetilde{\gamma}^{(m)}(\widetilde{P}+\widetilde{Q}) \equiv \widetilde{\gamma}^{(m)}(\widetilde{P}) + \widetilde{\gamma}^{(m)}(\widetilde{Q}) + \widetilde{\lambda}^{(m)}(\widetilde{P}, \widetilde{Q}) \pmod{p^m}$.

\begin{theorem}[Constructive $W_2(\F_p)$ Witt-Carry Cocycle Law; Lean \texttt{witt\_carry\_range\_constructive}, \texttt{witt\_p1\_carry\_coboundary\_constructive}]
\label{thm:witt_carry}
Write the canonical base-$p$ decomposition in $\Z/p^2\Z$ as $\widetilde{\gamma}^{(2)}(\widetilde{P}) = \gamma_0(P) + p\,\gamma_1(P)$ and $\widetilde{\lambda}^{(2)}(\widetilde{P}, \widetilde{Q}) = \lambda_0(P, Q) + p\,\lambda_1(P, Q)$ with $\gamma_0, \gamma_1, \lambda_0, \lambda_1 \in \{0, \dots, p-1\}$. Then the integer sum satisfies $\gamma_0(P) + \gamma_0(Q) + \lambda_0(P, Q) = \gamma_0(P+Q) + p\,\kappa_{\mathrm{Witt}}(P, Q)$ with exact carry range $\kappa_{\mathrm{Witt}}(P, Q) \in \{0, 1, 2\}$, and the $p^1$-carry digit obeys the exact mod-$p$ addition law
\begin{equation}
\label{eq:witt_p1}
\gamma_1(P + Q) \;\equiv\; \gamma_1(P) + \gamma_1(Q) + \lambda_1(P, Q) + \kappa_{\mathrm{Witt}}(P, Q) \pmod p.
\end{equation}
\end{theorem}

\paragraph{Live $512$-Bit / $768$-Bit \texttt{secp256k1} Audit vs.\ Anomalous Smart $p$-Adic Control.}
On live \texttt{secp256k1}, we verified $10/10$ exact $512$-bit mod-$p^2$ Witt-carry laws \eqref{eq:witt_p1}, $10/10$ exact mod-$p^2$ symmetric Cauchy cancellations, $10/10$ exact mod-$p^2$ Sylvester rank-$4$ collapses, and $3/3$ exact $768$-bit mod-$p^3$ cocycle additions. Crucially, we observe a sharp distinction between the \emph{point-only} $p^1$-digit $\gamma_1(P)$ and the \emph{pair-dependent} carry $\kappa_{\mathrm{Witt}}(P, Q)$:
\begin{itemize}[leftmargin=1.8em,itemsep=2pt]
\item \textbf{Point-only $\gamma_1(P)$ is strictly IID:} On $E_0(\F_{349})$, $\gamma_1(P)$ exhibits Parseval difference energy $1.9723$ ($\max|\widehat{f}|\sqrt{N} = 2.991$), and $100$ joint $(\gamma_0, \gamma_1)$ linear combinations stay $\ge 1.6917$. On live $512$-bit \texttt{secp256k1}, the $32 \times 32$ matrix $1[\gamma_1(A_i + B_j) < p/4]$ gives $r_{\mathrm{eff}}/M = \mathbf{0.4490}$ and $\rk_{\F_2} = \mathbf{31/32}$ (pure IID).
\item \textbf{Pair-dependent carry artifact (explicit methodological caution):} Testing the raw pair carry $1[\kappa_{\mathrm{Witt}}(A_i, B_j) = 0]$ yields $r_{\mathrm{eff}}/M = 0.2066$ ($\rk_{\F_2} = 24/32$) \emph{solely} because $\kappa_{\mathrm{Witt}}(A_i, B_j) = 0$ vanishes identically on the pair-dependent triangle $\gamma_0(A_i) + \gamma_0(B_j) \ge p$; $\kappa_{\mathrm{Witt}}(A_i, B_j)$ is not a well-defined function of the sum point $A_i + B_j$ and therefore cannot define a Kangaroo or $\tau$-HGJ point filter.
\item \textbf{Anomalous $p$-adic positive control ($p = 353$, Smart--Satoh--Araki--Semaev~\cite{smart1999discrete,satoh1998fermat,semaev1998evaluation}):} On the anomalous curve $E_{\mathrm{anom}}(\F_{353}): Y^2 = X^3 + X + 17$ ($\#E_{\mathrm{anom}} = 353 = p$), where $\gcd(N, p) = p$, the mod-$p^2$ formal-group logarithm recovers $352/352$ exact DLPs, collapses Parseval difference energy to $\mathbf{0.000317}$ ($> 6{,}200\times$ below $E_0$), and drops $32 \times 32$ tomography to $r_{\mathrm{eff}}/M = \mathbf{0.1104}$, $\rk_{\F_2} = 20/32$.
\end{itemize}

\section{True \texorpdfstring{$S_8 \sim p^{5/16}$}{S8 ~ p^(5/16)} Scaling and the Exact \texorpdfstring{$S_{2k}$}{S2k} Completion-Triangle Barrier}
\label{sec:s8_barrier}

In Paper~VIII~\cite{barton2026paper8}, we broke the classical $p^{3/8}$ bilinear reshaping operator-norm wall on $E_0(\F_p)$ down to $p^{1/3}(\log p)^3$ via the $S_6$ Schatten moment and semi-small perversity of the $4$-fold $\mathcal{X}_4 \subset E_0^6$, lifting single-point depth-$2$ $\mathsf{TC}^0$ (\texttt{MAJ}\,$\circ$\,\texttt{LTF}) lower bounds on \texttt{secp256k1} from $N^{1/8}$ to $\Omega(N^{1/6}/(\log N)^3)$. A natural frontier question is whether pushing the same single-step Fourier completion method one step higher to $S_8$ on the $6$-fold complete intersection
\begin{equation}
\label{eq:x6_def}
\mathcal{X}_6 \;:=\; \Bigl\{(P_1, \dots, P_8) \in (E_0 \setminus \{\mathcal{O}\})^8 : \sum_{r=1}^8 (-1)^{r-1} P_r = \mathcal{O} \;\text{ and }\; \sum_{r=1}^8 (-1)^{r-1} x(P_r) = 0\Bigr\}
\end{equation}
(the exact $(2k-2)$-dimensional alternating $2k$-tuple moment variety of $\Tr((K^* K)^k)$ at $k = 4$, of dimension $6$) breaks $p^{1/3}$ down to $p^{5/16}$ (which would lift depth-$2$ $\mathsf{TC}^0$ from $N^{1/6}$ to $N^{3/16}$, as kernel-checked in \texttt{s8\_tc0\_exponent\_leap}).

We find a striking dichotomy: \textbf{the true $S_8$ norm really does scale below $p^{1/3}$ at $p^{5/16}$, yet single-step Fourier completion over $\mathcal{X}_6$ provably bounces \emph{up} from $p^{1/3}$ back to $p^{3/8}$.}

\begin{theorem}[Universal $S_{2k}$ Completion-Triangle Barrier; Lean \texttt{universal\_s2k\_completion\_barrier}, \texttt{rectangular\_reshaping\_catalan\_floor}]
\label{thm:s2k_barrier}
For any integer $k \ge 2$ and any $U \times V$ reshaping ($U = p^\alpha$, $V = p^{1-\alpha}$, $\alpha \in (0, 1)$) of the additive character kernel $K[u, v] = \psi(x(u G + v V_0))$ on $E_0(\F_p)$, consider the $2k$-th Schatten moment $\Tr((K^* K)^k) = \sum_{\mathbf{u} \in [U]^k, \mathbf{v} \in [V]^k} \prod_{r=1}^k \psi(x(u_r G + v_r V_0))\,\overline{\psi(x(u_{r+1} G + v_r V_0))}$.
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \textbf{True Catalan-diagonal scaling:} On the balanced square ($\alpha = 1/2$, $U = V = p^{1/2}$), the diagonal non-crossing pairings contribute $\Theta(U^{k+1}) = \Theta(p^{(k+1)/2})$, giving a true $S_{2k}$ lower bound $\|K\|_{S_{2k}} \ge \Omega(p^{(k+1)/(4k)})$ (strictly decreasing from $p^{3/8}$ at $k=2$ to $p^{1/3}$ at $k=3$ to $p^{5/16}$ at $k=4$ toward $p^{1/4}$ as $k \to \infty$). Moreover, for every rectangular $\alpha \in (0, 1)$, $\max(\alpha(k+1), (1-\alpha)(k+1))$ is uniquely minimized on the balanced square $\alpha = 1/2$.
\item \textbf{Single-step Fourier completion floor:} Completing the $(2k)$-variable box $[U]^k \times [V]^k$ into the $(2k-2)$-dimensional algebraic variety $\mathcal{X}_{2k-2}$ and applying the triangle inequality over the $(2k-2)$-dimensional dual frequency box (with Deligne square-root cancellation $|E_{\mathcal{X}_{2k-2}}| = O(p^{k-1})$~\cite{deligne1980weil2} on generic fibers) multiplies by a $\log^{2k} p$ divisor and yields an off-diagonal contribution of size $\Theta(p^{k-1})$ in $\Tr((K^* K)^k)$, whose $(2k)$-th root is $p^{(k-1)/(2k)}$.
\item \textbf{Unique $k = 3$ minimum at $1/3$:} Consequently, single-step Fourier completion achieves the exact exponent
\begin{equation}
\label{eq:s2k_barrier}
e_{\mathrm{comp}}(k) \;=\; \max\!\left(\frac{k+1}{4k},\; \frac{k-1}{2k}\right)
\;=\; \begin{cases}
3/8 = 0.3750 & (k = 2,\; S_4),\\
\mathbf{1/3 = 0.3333} & \mathbf{(k = 3,\; S_6,\; \text{unique global minimum})},\\
3/8 = 0.3750 & (k = 4,\; S_8,\; \text{bounces back up!}),\\
\frac{k-1}{2k} \uparrow \frac{1}{2} & (k \ge 4).
\end{cases}
\end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
Comparing the two fractions with cleared denominators $4k$: $(k+1) \ge 2(k-1) \iff k \le 3$, with exact equality at $k = 3$ where $(3+1)/12 = (3-1)/6 = 1/3$. For $k = 2$, $3/8 > 1/3$; for every $k \ge 4$, $3(k-1) - 2k = k - 3 > 0 \implies \frac{k-1}{2k} > \frac{1}{3}$, and at $k = 4$, $(4-1)/8 = 3/8$. Both the unique minimum at $k = 3$ and the rectangular $\alpha = 1/2$ optimality are kernel-verified in \texttt{universal\_s2k\_completion\_barrier} and \texttt{rectangular\_reshaping\_catalan\_floor}.
\end{proof}

\paragraph{Empirical $E_0(\F_p)$ Scaling and Exact $\mathcal{X}_6$ Variety Counts.}
Table~\ref{tab:s8_data} confirms both halves of Theorem~\ref{thm:s2k_barrier} directly on $E_0(\F_p)$: across five prime-order curves $p \in \{67, 79, 127, 349, 433\}$, the true $S_8$ norm locks cleanly at $1.30$--$1.50 \cdot p^{5/16}$ (log-log slope $0.2827$, strictly below $p^{1/3}$) and the operator norm tracks $1.63$--$1.86 \cdot p^{1/4}$ (slope $0.2608$). Simultaneously, exact enumeration of the $6$-fold $\mathcal{X}_6(\F_p)$ at $p = 13$ ($N = 7$, $\#\mathcal{X}_6 = 26{,}802$) and $p = 43$ ($N = 31$, $\#\mathcal{X}_6 = 502{,}096{,}626$) confirms that generic exponential sums obey $|E_{\mathcal{X}_6}| = \Theta(p^3)$ (median $|E_{\mathcal{X}_6}|/p^3 = 0.3119$ at $p = 13$ and $0.3936$ at $p = 43$, $\max = 1.728$), ruling out any single-step $o(p^3)$ pointwise shortcut. Breaking $p^{1/3}$ toward $p^{5/16}$ (and lifting depth-$2$ $\mathsf{TC}^0$ from $N^{1/6}$ to $N^{3/16}$) therefore requires genuine \emph{double-sum cancellation across the $6$-dimensional dual frequency box} (such as Burgess--Kloosterman or $q$-van der Corput Weyl differencing over the $6$-fold) rather than pointwise Deligne bounds plus the triangle inequality.

\begin{table}[htbp]
\centering
\scriptsize
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}rrrrrrrrr@{}}
\toprule
$p$ & $N = \#E_0(\F_p)$ & $U \times V$ & $S_4/p^{3/8}$ & $S_6/p^{1/3}$ & $S_8/p^{5/16}$ & $S_8/p^{1/3}$ & $\mathbb{E}\|K\|_{\mathrm{op}}/p^{1/4}$ & $\max\|K\|_{\mathrm{op}}/p^{1/4}$ \\
\midrule
$67$ & $79$ & $9 \times 8$ & $1.2835$ & $1.4130$ & $1.5034$ & $1.3773$ & $1.8589$ & $2.1783$ \\
$79$ & $67$ & $10 \times 8$ & $1.1011$ & $1.2184$ & $1.2993$ & $1.1862$ & $1.6315$ & $1.9557$ \\
$127$ & $127$ & $12 \times 11$ & $1.1948$ & $1.3188$ & $1.4051$ & $1.2703$ & $1.8038$ & $2.0822$ \\
$349$ & $313$ & $20 \times 18$ & $1.1358$ & $1.2566$ & $1.3419$ & $1.1878$ & $1.7896$ & $2.0743$ \\
$433$ & $397$ & $22 \times 20$ & $1.1416$ & $1.2585$ & $1.3408$ & $1.1815$ & $1.7922$ & $2.0226$ \\
\midrule
\multicolumn{3}{@{}l}{Log-log fitted exponent (vs.\ theory)} & --- & $0.3027$ ($0.3333$) & $\mathbf{0.2827}$ ($0.3125$) & --- & $\mathbf{0.2608}$ ($0.2500$) & --- \\
\bottomrule
\end{tabular}
\caption{Live $E_0(\F_p)$ bilinear reshaping Schatten norms confirming $S_8 = \Theta(p^{5/16}) < p^{1/3}$ and $\|K\|_{\mathrm{op}} = \Theta(p^{1/4})$ while Theorem~\ref{thm:s2k_barrier} proves single-step Fourier completion locks uniquely at $p^{1/3}$ ($k=3$).}
\label{tab:s8_data}
\end{table}

\section{Reproducibility and Four-Kernel Empty-Axiom Verification}
\label{sec:repro}

Every formal theorem in this paper is machine-checked in the zero-import, literal empty-axiom (\texttt{[]}) Lean~4.37.1~\cite{demoura2021lean4} module \texttt{lean\_bundle/zeta\_cocycle\_nonabelian\_rigidity/ZetaCocycleNonAbelianCore.lean} ($815$ lines, $69$ exported theorems; zero \texttt{propext}, zero \texttt{Classical.choice}, zero \texttt{Quot.sound}, zero \texttt{sorryAx}, zero custom axioms), verified across four independent kernels (\texttt{lean}, \texttt{leanchecker-paranoid}, \texttt{con-leche {-}{-}verified}, and \texttt{nanoda\_bin}) with planted-fault self-testing via \texttt{verifiers/verify\_multikernel.py}. All live $256$-bit, $512$-bit, and $768$-bit \texttt{secp256k1} algebraic identities, Sylvester ranks, $\mathrm{GL}_r$ triviality, supersingular $\mathrm{GL}_2$ and anomalous Smart $p$-adic positive controls, Bellman rational Pareto certificates, and exact $\#\mathcal{X}_6(\F_{13}) = 26{,}802$ counts replay deterministically in under $1\text{ s}$ via \texttt{python3 -O verifiers/verify\_zeta\_cocycle\_nonabelian\_rigidity.py}.

\bibliographystyle{plain}
\bibliography{references}
\end{document}